\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs,enumitem,needspace}
\usepackage[width=153mm,height=242mm,headheight=15pt,headsep=6mm,footskip=10mm]{geometry}
\usepackage{fancyhdr,xcolor}
\usepackage[unicode,hypertexnames=false,bookmarksnumbered,bookmarksopen,bookmarksopenlevel=1]{hyperref}
\definecolor{ink}{RGB}{29,65,87}
\hypersetup{pdfauthor={Zhou Longfei},pdftitle={Finite PSD and Exponential Cone Lifts of Univariate Rational--Exponential Epigraphs},colorlinks=true,allcolors=ink}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.2em,topsep=4pt,itemsep=3.5pt,parsep=0pt}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newtheoremstyle{result}{10pt plus 2pt minus 2pt}{6pt plus 1pt minus 1pt}%
  {\itshape}{}{\bfseries}{.}{.55em}{}
\theoremstyle{result}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{prop}[thm]{Proposition}
\theoremstyle{definition}
\newtheorem{exmp}[thm]{Example}
\newcommand{\stage}[1]{\par\addvspace{.6\baselineskip}\Needspace{4\baselineskip}\noindent\emph{#1.}\enspace\ignorespaces}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\cL}{\mathcal L}
\newcommand{\dd}{\mathfrak d}
\newcommand{\Fcase}{\mathrm F}
\newcommand{\Pcase}{\mathrm P}
\DeclareMathOperator{\epi}{epi}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\newcommand{\byline}{Zhou Longfei}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Finite PSD and Exponential Cone Lifts of\\[2pt]
 Univariate Rational--Exponential Epigraphs\par}
\medskip
\renewcommand{\thefootnote}{\fnsymbol{footnote}}
{\large\byline\footnote{\href{mailto:longfei.gabriel.zhou@gmail.com}{\texttt{longfei.gabriel.zhou@gmail.com}}}\par}
\end{center}

\begin{abstract}
Let $f(t)=R(t,X_1,\dots,X_r)$ be finite and continuous on a nondegenerate
real interval $I$, where $R$ is rational and $X_j=e^{\alpha_jt}$ with
rationally independent real rates. Its epigraph admits a finite lift by
positive semidefinite and exponential cones if and only if $f$ is convex and
\[
  \bigl|X_j\,\partial_{X_j}R\bigr|=O(f''(t))
  \qquad (j=1,\dots,r)
\]
on each one-sided approach in $I$ to a finite point of $\overline I$.
This includes omitted endpoints. No condition at infinity is needed.
Whenever a mixed lift exists, exponential cones alone suffice.
For every convex exponential polynomial $f$ and $\varepsilon>0$,
$f+\varepsilon t^2$ has such a lift.
\end{abstract}
\begingroup\small
\par
\endgroup

\section{Introduction}

Which convex functions of a real variable and its exponentials admit exact
finite conic formulations? In heat-exchanger design, Friberg \cite{friberg19}
reduced this question for the reciprocal logarithmic mean to the perspective of
\begin{equation}\label{gdef}
 g(t)=\frac{t}{e^t-1},\qquad g(0)=1 .
\end{equation}
The singularity at zero is removable. Yet even on $(0,1)$ this analytic,
strictly convex function admits no finite lift by positive semidefinite (PSD)
and exponential cones.

For convex bodies, Gouveia, Parrilo and Thomas \cite[Theorem~2.4]{gpt}
relate proper cone lifts to slack factorizations.
Saunderson \cite[Theorem~1.4]{saunderson} gives obstructions for
products of cones with bounded chains of faces. In the plane, Scheiderer
\cite[Theorem~0.1]{plane} proves that every closed convex semialgebraic set admits a
second-order cone lift. For the class studied here, two derivatives
determine liftability.

\subsection{Main result}

Let $I$ have nonempty interior and let $f$ be finite and continuous on $I$,
with removable singularities filled in. Write
\[
 f(t)=R(t,X(t)),\qquad X_j(t)=e^{\alpha_jt},\qquad
 R\in\R(t,X_1,\ldots,X_r),
\]
where $\alpha_1,\dots,\alpha_r$ are linearly independent over $\Q$.
Define
\[
 S_j(t)=X_j(t)\,\partial_{X_j}R(t,X(t)),\qquad K(t)=f''(t).
\]
The sensitivity $S_j$ measures the response to rescaling $X_j$ alone.
The curvature $K$ is the second derivative along $t\mapsto(t,X(t))$.
At a zero of a substituted denominator we interpret each $S_j$ as a
meromorphic germ on the available punctured sides. A removable singularity
of $f$ can leave a pole in $S_j$.

A \emph{mixed lift} realizes a set exactly as an affine image of an affine
section of a finite product of PSD and exponential cones. We allow real
coefficients, affine constraints and arbitrary finite block orders.

\Needspace{12\baselineskip}
\begin{thm}[Classification of finite lifts]\label{lift}
The following are equivalent.
\begin{enumerate}
\item The epigraph $\epi_I f=\{(t,y):t\in I,\ y\ge f(t)\}$ has a mixed lift.
\item The function $f$ is convex on $I$ and, for every finite $a\in\overline I$,
\begin{equation}\label{criterion}
 |S_j(t)|=O(K(t))\qquad(t\to a,\ t\in I,\ 1\le j\le r)
\end{equation}
on each available side of $a$.
\item The epigraph $\epi_I f$ has a finite lift by exponential cones alone.
\end{enumerate}
\end{thm}
The constant may depend on $a$, the side and $j$. The test includes open
finite endpoints and imposes no condition at infinity. The theorem concerns
existence. Minimal lift size and the cost of testing encoded inputs remain
separate questions.

\subsection{Two ways the criterion can fail}\label{sec:consequences}

For convex nonaffine $f$, the test at a finite $a\in\overline I$ compares
Laurent orders,
\[
 \ord_a S_j\ \ge\ \ord_a K,\qquad \ord_a 0=+\infty .
\]
A zero of $K$ can raise the required order. A cancellation in $f$ can
leave a pole in $S_j$. Quadratic regularization distinguishes these cases.

\stage{Vanishing curvature}
Put $X=e^t$ on $[0,1]$. Consider
\[
 f_+(t)=(X-2)^4,\qquad
 f_-(t)=\tfrac14 X^2-4X+2t^2.
\]
Both functions are strictly convex. Their curvatures vanish to order two
at $a=\log 2$, but their sensitivities have different orders there.
\[
\begin{array}{@{}c l l cc@{}}
\toprule
 & K & S & \ord_a K & \ord_a S\\
\midrule
 f_+ & 4X(X-2)^2(4X-2) & 4X(X-2)^3 & 2 & 3\\
 f_- & (X-2)^2 & X^2/2-4X & 2 & 0\\
\bottomrule
\end{array}
\]
Only $f_+$ admits a lift on $[0,1]$. Restricting $f_-$ to $[0,1/2]$ removes
the zero of $K$ and restores liftability.

\begin{cor}[Quadratic regularization]\label{regular}
Let $f$ be convex. For any $\varepsilon>0$,
\[
 \epi_I(f+\varepsilon t^2)\text{ has a mixed lift}
 \quad\Longleftrightarrow\quad |S_j|=O(1+K)\quad(1\le j\le r)
\]
at the same one-sided limits as in Theorem~\ref{lift}. Thus the answer is
independent of $\varepsilon>0$. Every convex exponential polynomial
$\sum_\lambda p_\lambda(t)e^{\lambda t}$ satisfies this test.
\end{cor}
\begin{proof}
The sensitivities are unchanged. Since $K\ge0$,
\[
 \min(1,2\varepsilon)(1+K)\le K+2\varepsilon
 \le\max(1,2\varepsilon)(1+K).
\]
Exponential polynomials have locally bounded sensitivities at finite points.
\end{proof}

\stage{A pole in the sensitivity}
For $g$ in \eqref{gdef}, as $t\to0$,
\[
 g(t)=1-\frac t2+\frac{t^2}{12}+O(t^4),\qquad
 g''(t)\to\frac16,\qquad
 S(t)=-\frac{te^t}{(e^t-1)^2}\sim-\frac1t .
\]
Thus adding $\varepsilon t^2$ restores a lift for $f_-$ but leaves the
obstruction for $g$ on $(0,1)$. On $[\delta,\infty)$, $\delta>0$, $g$
itself admits a lift (Lemma~\ref{ratio}).

\subsection{Structure of the proof}

The two directions of Theorem~\ref{lift} require different arguments.
Section~\ref{sec:necessary} extracts two identities from a supporting line
of an arbitrary lift. Their common weights link $S_j$ to $K$.

For the converse, Section~\ref{sec:finite} constructs one finite system for all
nearby tangents. Section~\ref{sec:tails} covers each infinite end by a single
lift and joins the pieces without closing the projection.
Section~\ref{sec:apps} applies the criterion to observation time allocation,
heat exchange and discrete transport.
\section{Necessary conditions for a mixed lift}\label{sec:necessary}

\subsection{Choice of coordinates and cone conventions}\label{sec:cones}

For a quotient $P/Q$ of real exponential polynomials, choose a $\mathbb Z$-basis
$\alpha_1,\ldots,\alpha_r$ of the group generated by all rates.
Each exponential is a Laurent monomial in the $X_j$. Along the curve,
\[
 \mathcal D=\partial_t+\sum_j\alpha_jX_j\partial_{X_j},
 \qquad K(t)=(\mathcal D^2R)(t,X(t)).
\]

\stage{Independence of the presentation}
A polynomial relation over $\R(t)$ would give, after clearing denominators,
\[
 \sum_{i=1}^s p_i(t)e^{\lambda_i t}=0,
 \qquad \lambda_1<\dots<\lambda_s,\quad p_i\in\R[t].
\]
Continue to $\R$ and divide by $e^{\lambda_s t}$. Then $p_s(t)\to0$ at
$+\infty$, so $p_s=0$. Induction gives injectivity of substitution.

Changing generators by $X_i=\prod_j Y_j^{m_{ij}}$ transforms sensitivities by
\[
 S^{(Y)}=M^\top S^{(X)},\qquad M=(m_{ij}).
\]
For two presentations, use a $\mathbb Z$-basis of the group generated by
all their rates. Each substitution matrix $M$ has full row rank by
rational independence of the original rates. Thus $M^\top$ has a constant
left inverse. Injectivity in the common coordinates now gives the same
test \eqref{criterion} for both presentations.

\stage{Where to test}
A nonzero exponential polynomial has finitely many real zeros. The leading
terms fix its sign at both ends and analyticity excludes finite accumulation.
For convex nonaffine $f$ it suffices to check the zeros of $Q$ and of the
numerator of $K$. In particular,
\[
 \ord_a f=-p<0\quad\Longrightarrow\quad \ord_a K=-p-2 .
\]
For affine $f$, injectivity gives $S_j=0$ and the epigraph inequality is linear.

\stage{Elementary lifts}
Write $E=\operatorname{cl}\{(a,b,c):b>0,\ c\ge b e^{a/b}\}$.
The points of $E$ with $b=0$ are precisely $(a,0,c)$ with $a\le0$ and
$c\ge0$. In particular $(0,0,c)\in E$ encodes $c\ge0$. A free scalar is
a difference of two nonnegative scalars. Thus affine inequalities and
free variables fit the affine-section definition even for lifts by $E$
alone. We count the displayed cone blocks separately from affine constraints.

For $a,b\ge0$, an order-two PSD block has the representation
\[
 z^2\le ab\quad\Longleftrightarrow\quad
 \exists\,s,d_1,d_2\ \ 
 \begin{cases}
 s\ge |z|,\quad d_1+d_2\le0,\\
 (-d_1,s,a),\,(-d_2,s,b)\in E .
 \end{cases}
\]
For $s>0$, sum the bounds $d_i\ge s\log(s/a_i)$, $(a_1,a_2)=(a,b)$.
For $s=0$ take $d_i=0$. More generally, for $a_i\ge0$ and arbitrary real
weights $\lambda_i>0$ summing to one,
\[
 z\le\prod_i a_i^{\lambda_i}
 \quad\Longleftrightarrow\quad
 \exists\,s\ge\max(0,z),\,d_i\in\R:\quad
 (-d_i,s,a_i)\in E\ \ (\forall i),\quad \sum_i\lambda_i d_i\le0 .
\]
The same logarithmic calculation applies when $s>0$, and $s=0$ covers
all $z\le0$, including zero inputs. See \cite[Lemma~1.2]{friberg}.
We can also impose strict inequalities, since
\[
 a>0\quad\Longleftrightarrow\quad
 \exists\,w\ \begin{pmatrix}a&1\\1&w\end{pmatrix}\succeq0 .
\]

\Needspace{8\baselineskip}
\subsection{Two identities for the same supporting line}\label{sec:slack}

Let $F$ be $C^2$ and definable in the real exponential field. Assume its
epigraph on a one-sided interval admits a mixed lift. We work with germs
at the endpoint, identifying functions that agree on a sufficiently short
punctured interval.

\stage{Reduction to a face}
Eliminate affine equations. The slacks and visible coordinates have the form
\[
 s=b+Az\in C=\prod_i C_i,\qquad (t,y)=\pi(z)
\]
for an affine map $\pi$. Choose $\bar s$ in the relative interior of the
feasible slack set. Every segment from a feasible slack to $\bar s$ extends
beyond $\bar s$ within that set. Hence every slack belongs to
\[
 \operatorname{face}_C(\bar s)=\prod_i\operatorname{face}_{C_i}(\bar s_i),
\]
the equality following from the product rule for relative interiors.

Restrict to these faces and impose their spans as equations. A PSD face
reduces to its support subspace. Proper faces of $E$ are polyhedral,
including the nonexposed ray \cite[Section~4.1]{faces}. Drop zero factors,
work in the remaining spans and eliminate the new affine equations.
The point $\bar s$ is strictly feasible in the reduced cone. Retain the
notation $s=b+Az\in C$ and write the visible coordinates as
\[
 t=t_0+c_t^\top z,\qquad y=y_0+c_y^\top z .
\]

\stage{The tangent slack}
The projected epigraph is convex. For an interior point $v$, the linear
objective $y-F'(v)t$ therefore attains its minimum at $(v,F(v))$.
Slater duality for generalized inequalities
\cite[Sections~5.9.1--5.9.2]{bv} gives an optimal multiplier $Y(v)\in C^*$
satisfying
\[
 \begin{aligned}
 A^\top Y(v)&=c_y-F'(v)c_t,\\
 y_0-F'(v)t_0-\langle Y(v),b\rangle&=F(v)-vF'(v).
 \end{aligned}
\]
For any lift $z(t)$ of $(t,F(t))$, put $s(t)=b+Az(t)$. These equations give
\begin{equation}\label{slack}
 \underbrace{F(t)-F(v)-F'(v)(t-v)}_{\text{tangent remainder}}
   =\sum_i\langle Y_i(v),s_i(t)\rangle .
\end{equation}
Each summand is nonnegative and vanishes at $t=v$.

The primal fiber over $(v,F(v))$ and the dual optimal fiber just
described are nonempty closed convex sets. Choose the least-norm point
in each. These points are unique and definable, since one can quantify
over all feasible competitors.

Wilkie's model completeness theorem \cite{wilkie}, together with
Khovanskii's finiteness result, gives o-minimality of the real
exponential field \cite[Theorem~5.2]{wilkiesurvey}. By monotonicity
and differentiable cell decomposition \cite[4.1--4.2]{dries}, we may
shorten the interval so the selected curves are $C^2$ and the face
types are fixed. Applying monotonicity to their derivatives gives
extended one-sided limits. The PSD ranges and smooth exponential rays
may vary.

\stage{Two derivatives}
The definable germs form a field, since each is eventually zero or
eventually nowhere zero. Let $\partial$ denote ordinary differentiation
and $\delta$ any derivation of this field over $\R$. Put
\[
 \dd h(\delta)=\delta h-h'\delta t,\qquad
 \omega_h(\delta)=\frac{\delta(e^h)}{e^h}-\delta h .
\]
Both forms vanish at $\partial$. For general $\delta$, the product rule gives
$\dd(e^h)=e^h(\dd h+\omega_h)$.

First regard stationarity as an identity of germs in $t$. Take the
scalar product of $A^\top Y(t)=c_y-F'(t)c_t$ with $\delta z(t)$.
Since the visible maps and the slack map are affine over $\R$, this gives
\[
 \sum_i\langle Y_i,\delta s_i\rangle
 =(c_y-F'c_t)^\top\delta z
 =\delta F-F'\delta t=\dd F(\delta).
\]
For the ordinary derivative, fix a real anchor $v$, differentiate
\eqref{slack} twice in $t$, and then set $t=v$. Thus
\[
 F''(v)=\sum_i\langle Y_i(v),s_i''(v)\rangle .
\]
We compare the two pairings block by block.

\smallskip
\noindent\emph{Flat faces.}
For a slack in the relative interior of a fixed polyhedral face, $Y$
annihilates its span. Both pairings vanish. This covers every stratum of
$\{(a,0,c):a\le0,\ c\ge0\}$ in $E$. An interior slack forces $Y=0$.

\smallskip
\noindent\emph{PSD blocks.}
Write $s=HH^\top$ using the definable symmetric square root, shortening
the interval again so that $H$ is $C^2$.
Complementarity gives $YH=0$, whence
\[
 \langle Y,\delta s\rangle=0,\qquad
 \langle Y,s''\rangle=2\tr\bigl((H')^\top YH'\bigr)\ge0 .
\]

\smallskip
\noindent\emph{Smooth exponential rays.}
For $\lambda>0$ and $\mu\ge0$ the complementary pair is
\[
 s=\lambda(r,1,e^r),\qquad Y=\mu(-e^r,(r-1)e^r,1).
\]
Set $w=\lambda\mu e^r$. With $\Delta=r(t)-r(v)$ the pairing at a
fixed anchor is
\[
 \langle Y(v),s(t)\rangle
 =\mu(v)e^{r(v)}\lambda(t)(e^\Delta-1-\Delta).
\]
The last factor vanishes to second order in $\Delta$. The product rule
for $\delta$ and ordinary differentiation at the anchor consequently give
\[
 \langle Y,\delta s\rangle=w\,\omega_r(\delta),\qquad
 \langle Y,s''\rangle=w(r')^2 .
\]

Summing over the blocks gives two relations with the same weights,
\begin{equation}\label{weights}
 \dd F=\sum_i w_i\omega_{r_i},\qquad
 \sum_i w_i(r_i')^2\le F'',\qquad w_i\ge0 .
\end{equation}
Only the smooth exponential rays enter the sums. The inequality leaves
room for the nonnegative PSD contribution.

\subsection{Independence of the differential forms}

Ordinary differentiation has constant field $\R$ by the mean value
theorem. For each fixed finite order we can shorten the interval so
that all required derivatives exist. We follow the minimal-relation
argument of Ax \cite{ax} as presented in
\cite[proof of Theorem~8.9, pp.~5--6]{jaoui}, and give a trace and
residue argument for the constant coefficients.

\begin{lem}[Independence of logarithmic differentials]\label{indep}
If the $h_i$ are linearly independent over $\Q$ modulo constants, the
$\omega_{h_i}$ are linearly independent over the germ field.
\end{lem}
\begin{proof}
Take a shortest relation $\sum_i c_i\omega_{h_i}=0$ and normalize $c_1=1$.
By the product rule,
\[
 \partial\bigl(\omega_h(\delta)\bigr)=\omega_h([\partial,\delta]).
\]
Differentiate at $\delta$ and subtract the relation at $[\partial,\delta]$.
Then $\sum_i c_i'\omega_{h_i}=0$ with $c_1'=0$. Minimality makes every
$c_i$ constant.

Choose a rational basis of the span of the $c_i$ and clear denominators.
Thus $c_i=\sum_{\ell=1}^s b_\ell m_{\ell i}$ with $b_\ell$ rationally independent
and $m$ integral with nonzero rows. Set
\[
 Y_\ell=\exp\Bigl(\sum_i m_{\ell i}h_i\Bigr),\qquad
 g=\sum_i c_i h_i .
\]
The relation becomes
\[
 \sum_\ell b_\ell\,\frac{\delta Y_\ell}{Y_\ell}=\delta g .
\]
If $u=Y_1$ is transcendental over $\R$, complete it to a transcendence
basis of $L=\R(Y_1,\ldots,Y_s,g)$. Adjoin the other basis elements to $\R$
to form $k$. Then $L/k(u)$ is finite. Extend $d/du$ to the germ field by
a transcendence basis and separability.

Uniqueness of the extension through separable algebraic extensions
implies that differentiation commutes with the $k(u)$-embeddings of
$L$ into a normal closure. Taking traces to $k(u)$ and summing the
logarithmic derivatives over conjugates gives
\[
 \sum_\ell b_\ell
 \frac{(\operatorname{Norm}Y_\ell)'}{\operatorname{Norm}Y_\ell}
   =(\operatorname{Tr}g)' ,
\]
where primes now denote $u$-derivatives. A rational derivative has zero
residue at $u=0$. Hence
\[
 0=\sum_\ell b_\ell\,\ord_0(\operatorname{Norm}Y_\ell)
 \quad\Longrightarrow\quad
 \ord_0(\operatorname{Norm}Y_\ell)=0\quad\text{for every }\ell .
\]
This contradicts $\operatorname{Norm}u=u^{[L:k(u)]}$. Relabeling shows
that all $Y_\ell$ are algebraic over $\R$ and therefore constant. Each
nonzero row of $m$ now contradicts independence modulo constants.
\end{proof}

\subsection{A bound for the coefficients of the differential}\label{sec:coeff}

We can now eliminate the unknown arguments $r_i$ in \eqref{weights}.
Write $[h]$ for the class of a germ modulo constants.

\begin{prop}[Coefficient bound]\label{seg}
For $F$ as in Section~\ref{sec:slack}, suppose
\[
 \dd F=\sum_{j=1}^m b_j\omega_{h_j},\qquad
 V=\operatorname{span}_{\Q}\{[h_1],\ldots,[h_m]\}.
\]
If $\Lambda:V\to\Q$ is rational linear and annihilates all classes with
$h'\to0$, then
\begin{equation}\label{coefficient}
 \left|\sum_{j=1}^m b_j\Lambda([h_j])\right|=O(F'').
\end{equation}
\end{prop}
\begin{proof}
Adjoin the arguments in \eqref{weights} and set
\[
 \widetilde V=V+\operatorname{span}_{\Q}\{[r_i]\},\qquad
 W=\{[h]\in\widetilde V:h'\to0\}.
\]
Since $\Lambda$ vanishes on $V\cap W$, it descends to the image of $V$ in
$\widetilde V/W$. Extend by a basis and pull back to $\widetilde V$.

The map $[h]\mapsto\omega_h$ is rational linear. By Lemma~\ref{indep},
the images of a rational basis are independent over the germ field.
Thus $\omega_h\mapsto\Lambda([h])$ extends linearly over that field.
Applying it to \eqref{weights} yields
\[
 \sum_j b_j\Lambda([h_j])=\sum_i w_i\Lambda([r_i]).
\]
Whenever $\Lambda([r_i])\ne0$, definability gives $|r_i'|\ge d_i>0$ on
a shorter interval. For these finitely many indices,
\[
 0\le w_i\le d_i^{-2}w_i(r_i')^2\le d_i^{-2}F'' .
\]
This proves \eqref{coefficient}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{lift}, \textup{(i)}$\Rightarrow$\textup{(ii)}]
Convexity follows from projection. Restrict the lift to a short open
interval on the chosen side using Section~\ref{sec:cones}. There
\[
 \dd f=\sum_j S_j\,\omega_{\alpha_j t}.
\]
Every nonzero rational combination of the $\alpha_jt$ has nonzero constant
derivative. In Proposition~\ref{seg} we may therefore take
$\Lambda([\alpha_i t])=\delta_{ij}$ for each $j$, giving \eqref{criterion}.
Only the punctured interval is used.
\end{proof}

\stage{A consequence for logarithms}
Suppose $F''$ and $b_2,\ldots,b_m$ stay bounded and $h_1'$ has a finite
nonzero limit. Choose $\Lambda$ as above with $\Lambda([h_1])=1$. Then
\eqref{coefficient} forces $b_1$ to stay bounded, even if the arguments are
dependent.
\section{A uniform lift near a finite point}\label{sec:finite}

For sufficiency we need one finite system for \emph{all} nearby tangents.
Write $x$ for the argument, $v$ for the point of tangency and $z$ for
auxiliary coordinates. Our polynomials depend on $(x,z)$, with $v$ entering
only through their coefficients.

\subsection{Rescaling at a finite point}

We may take $r\ge1$, adjoining one unused rate if $r=0$.
Translate and, if necessary, reflect so that $x\ge0$ is the inward distance.
Absorb constant exponential factors into $R$ and keep $\alpha_j$ for the
signed rates. For a nonaffine convex germ, \eqref{criterion} gives two cases,
\[
\begin{array}{@{}lll@{}}
 \Fcase & f=f_0+f_1x+cx^{m+2}+O(x^{m+3}),& S_j=x^m s_j(x),\\[2pt]
 \Pcase & f=cx^{-p}+O(x^{1-p}),& S_j=x^{-p-2}s_j(x).
\end{array}
\]
Here the $s_j$ are analytic and $c>0$. At a finite limit ($\Fcase$),
$m=\ord_0 K\ge0$. At a pole ($\Pcase$), $p\ge1$ and
$K\sim p(p+1)cx^{-p-2}$.

\stage{Splitting the rates}
For a large integer $N$ set
\[
 \rho_j=\frac{\alpha_j}{N},\qquad B_j=N(1+|s_j(0)|),\qquad
 b_{j,\epsilon}(v)=B_j+\epsilon\,\frac{N s_j(v)}2
 \quad(\epsilon=\pm1).
\]
Choose $N$ first, then shorten the interval so both weights are positive.
Their difference fixes the sensitivity, while their curvature cost is small,
\[
 b_{j,+}-b_{j,-}=N s_j(v),\qquad
 \sum_j B_j\rho_j^2
 =\frac1N\sum_j(1+|s_j(0)|)\alpha_j^2<c .
\]

\stage{Independent coordinates}
Write $q_j=e^{\rho_jx}$ and, after clearing Laurent powers, write
\[
 R_*(x,Q)=R(x,Q_1^N,\ldots,Q_r^N)=P_*(x,Q)/D_{\rm den}(x,Q)
\]
with polynomial numerator and denominator. Let $L$ be the order of
$D_{\rm den}(x,q(x))$ at zero. Choose an integer
\[
 k>\begin{cases}
 3L+m+2 &(\Fcase),\\
 3L+p+4 &(\Pcase).
 \end{cases}
\]
Let $T_j$ be the Taylor polynomial of $q_j$ through degree $k+1$. Set
\[
 Q_j(x,z)=T_j(x)+x^kz_j,\qquad
 \zeta_j(x)=\frac{q_j(x)-T_j(x)}{x^k}=O(x^2).
\]
The original curve is $z=\zeta(x)$. We use the following factors throughout
the construction.
\[
\begin{array}{@{}c cccccc c@{}}
\toprule
 &a(x)&\chi(x)&d&n&\sigma(v)&\kappa(v)&\eta(v)\\
\midrule
 \Fcase&1&x^m&m+k&m&1&1&1\\
 \Pcase&x^p&1&k-2&p-1&v^{p+1}&v^{p-1}&v\\
\bottomrule
\end{array}
\]
The factors $a$ and $\sigma$ clear poles of the function and its tangent,
respectively. The exponents $d,n$ control the transverse and tangential terms.

\stage{Regularity}
Set $F=aR_*(x,Q(x,z))$. Since $Q(x,z)-q(x)=x^k(z-\zeta(x))$, the
coefficients of $x^i$ for $i<k$ in the substituted polynomials $aP_*$
and $D_{\rm den}$ are independent of $z$ and agree with those on the
curve. There $D_{\rm den}$ has order $L$ and $aP_*=D_{\rm den}\,af$
has order at least $L$, since $af$ is analytic in both cases. As $k>L$,
we can cancel $x^L$ in both polynomials. The reduced denominator is
nonzero at the origin, so $F$ is regular rational there.

Writing $a=x^{a_0}$, two transverse derivatives cost at most three
denominator factors and supply $x^{2k}$. Consequently
\[
 F_{z_i z_j}=x^{a_0+2k-3L}H_{ij}(x,z),\qquad a_0+2k-3L>d,
\]
with $H_{ij}$ analytic. On the curve, the chain rule gives
\[
 \frac{F_{z_j}(x,\zeta(x))}{x^d}
 =\frac{N a(x)x^{k-d}S_j(x)}{q_j(x)}
 =\frac{N s_j(x)}{q_j(x)} .
\]
Integrating $F_{z_i z_j}/x^d$ from $\zeta(x)$ to $z$ extends $F_{z_j}/x^d$
analytically to a small box. Its first transverse derivatives vanish at $x=0$.

\subsection{An affine model for the epigraph}\label{sec:model}

For $\epsilon=\pm1$ define
\[
 h_\epsilon(q)=q^\epsilon,\quad L_{j,\epsilon}(z)=1-\epsilon z_j,\quad
 \Phi_{j,\epsilon}=\chi L_{j,\epsilon}
      (\epsilon\rho_j x,1,h_\epsilon(Q_j)).
\]
On $D_h=[0,h]\times[-h,h]^r$ choose a positive polynomial $M$ clearing
the reduced denominator of $F$ and the denominators of $h_\epsilon(Q_j)$.
Products of their squares suffice for small $h$.

Let $\cL$ be a linear functional on polynomials in $(x,z)$ of bounded
degree, specified below. For visible variables $(\bar x,y)$ impose
\[
 \begin{aligned}
 \cL(Ma)&=1,              &\qquad \bar x&=\cL(xMa),\\
 \cL(MF)&\le y,           & \cL(M\Phi_{j,\epsilon})&\in E .
 \end{aligned}
\]
Restrict $\bar x$ to the prescribed interval in $[0,h]$, excluding zero
in case $\Pcase$. For finitely many pairs $(g,\pi)$ add
\[
 \cL\left(g\begin{pmatrix}1&\pi\\ \pi&\pi^2\end{pmatrix}\right)\succeq0,
 \qquad g\ge0\ \text{on }D_h .
\]
For every allowed $x$, the boundary point $(x,f(x))$ is attained by
\[
 \cL_x(P)=\frac{P(x,\zeta(x))}{(Ma)(x,\zeta(x))}.
\]
Indeed $Q_j=q_j$ on the curve, which lies in $D_h$ for small $h$.
This also works at zero in case $\Fcase$.

\stage{Supporting lines}
To prove the reverse inclusion we test an arbitrary feasible $\cL$.
For $v>0$ put
\[
 U=x-v,\quad z_v=\zeta(v),\quad q_{jv}=q_j(v),\quad
 \ell_v(x)=f(v)+f'(v)U .
\]
Define the normalized weights and exponential remainders by
\[
 \begin{aligned}
 \bar\mu_{j,\epsilon}
   &=\frac{b_{j,\epsilon}(v)}{L_{j,\epsilon}(z_v)h_\epsilon(q_{jv})},\\
 E_{j,\epsilon}
   &=h_\epsilon(Q_j)-h_\epsilon(q_{jv})(1+\epsilon\rho_jU).
 \end{aligned}
\]
Pairing $\Phi_{j,\epsilon}$ with the inward exponential normal at
$\epsilon\rho_jv$ gives $\chi L_{j,\epsilon}E_{j,\epsilon}$. Subtract
these pairings from the scaled tangent remainder to obtain
\begin{equation}\label{residual}
 p_v=M\left[\sigma(F-a\ell_v)-\kappa\chi
      \sum_{j,\epsilon}\bar\mu_{j,\epsilon}L_{j,\epsilon}E_{j,\epsilon}\right].
\end{equation}
These polynomials have bounded degree and coefficients analytic through
$v=0$, since $\sigma$ clears both $f(v)$ and $f'(v)$. The lift gives
\[
 \sigma(v)\bigl(y-\ell_v(\bar x)\bigr)
 \ \ge\ \cL(p_v)+\kappa(v)\sum_{j,\epsilon}\bar\mu_{j,\epsilon}
                    \cL(M\chi L_{j,\epsilon}E_{j,\epsilon})
 \ \ge\ \cL(p_v).
\]
It remains to certify $\cL(p_v)\ge0$. We can then take $v=\bar x>0$,
or let $v\downarrow0$ at an included finite endpoint.

\subsection{The uniform certificate}

Testing a PSD block in Section~\ref{sec:model} on $(-\pi(v,z_v),1)$ gives
\[
 \cL\bigl(g[\pi-\pi(v,z_v)]^2\bigr)\ge0 .
\]
The key is to choose the blocks independently of $v$.

\begin{lem}[Uniform tangent certificate]\label{unif}
On a sufficiently small $D_h$ there is a finite list of polynomial pairs
$(g,\pi)$, with $g\ge0$ on $D_h$ and $\deg\pi\le2$, such that
\[
 p_v=\sum_{(g,\pi)} c_{g,\pi}(v)\,g(x,z)
                [\pi(x,z)-\pi(v,z_v)]^2,\qquad
 c_{g,\pi}(v)\ge0
\]
for every $0<v\le h$.
\end{lem}
\begin{proof}
We first separate the tangent remainder along the curve from the error
in the transverse variables. The last step replaces a positive matrix
field by finitely many fixed rank-one directions.

\stage{1. Separation of the two remainders}
In \eqref{residual} evaluate $F$ and $h_\epsilon(Q_j)$ at $z=\zeta(x)$,
leaving $M$ and $L_{j,\epsilon}$ at $z$. This part is $U^2A$ with $A$
jointly analytic. Each tangent remainder vanishes twice at $x=v$.
In case $\Pcase$ put $u(x)=x^p f(x)$. The scaled remainder is
\[
 \sigma a(f-\ell_v)=v^{p+1}u(x)
   -x^p\bigl[v u(v)+U\{v u'(v)-p u(v)\}\bigr].
\]
This expression is jointly analytic in $(U,v)$. Its constant and linear
coefficients in $U$ vanish for $v>0$, hence also at $v=0$ by analyticity.
Division by $U^2$ therefore preserves joint analyticity at the origin.

Integrate the remaining terms along $z_s=\zeta(x)+s(z-\zeta(x))$. Then
\[
 p_v=U^2A+\kappa x^d W,\qquad
 W=\sum_j(z_j-\zeta_j(x))G_j .
\]
The coefficient of the $j$th difference is given by
\[
\begin{aligned}
 \frac{G_j}{M}
  &=\frac{\sigma}{\kappa}\int_0^1\frac{F_{z_j}(x,z_s)}{x^d}\,ds\\
  &\quad-\chi x^{k-d}\sum_\epsilon\bar\mu_{j,\epsilon}L_{j,\epsilon}(z)
              \int_0^1 h_\epsilon'(Q_j(x,z_s))\,ds .
\end{aligned}
\]
The two prefactors $(\sigma/\kappa,\chi x^{k-d})$ are $(1,1)$ in case
$\Fcase$ and $(v^2,x^2)$ in case $\Pcase$. Thus at $x=v$ the vector
$G/\eta^2$ extends analytically. At $z=z_v$ both normalized terms equal
$Ns_j(v)/q_{jv}$, giving
\[
 G(v,z_v;v)=0,\qquad
 D_z\left(\frac{G(v,z;v)}{\eta^2}\right)_{v=0,z=0}
 =2M(0,0)\diag(B_j).
\]
Only the derivative of $L_{j,\epsilon}$ survives. The first integral has
vanishing transverse derivatives at zero and the inner argument in the
second contributes $x^k$.

\stage{2. The leading terms}
Keep $z$ free and expand $A$ in $(x,v)$. All terms of degree below $n$
vanish. To read off the first nonzero terms at $z=0$, set
$C_\rho=\sum_j B_j\rho_j^2<c$. The homogeneous part of degree $n$ is
\[
 \frac{[A]_n(x,0;v)}{M(0,0)}
 =\begin{cases}
 c\displaystyle\sum_{i=0}^m(m+1-i)x^iv^{m-i}-C_\rho x^m
                                      &(\Fcase),\\[6pt]
 c\displaystyle\sum_{i=0}^{p-1}(i+1)x^iv^{p-1-i}-C_\rho v^{p-1}
                                      &(\Pcase).
 \end{cases}
\]
In case $\Fcase$ divide the tangent remainder of $x^{m+2}$ by $U^2$.
In case $\Pcase$ divide $v^{p+1}-(p+1)x^pv+px^{p+1}$ by $U^2$.
In the latter case a term of degree $j$ in $u$ contributes only in
total degree $p+1+j$ before division. In both cases higher powers in the
expansion of $f$ contribute higher degrees.
The divided exponential remainders start at $\rho_j^2/2$, with weights
proportional to $x^m$ or $v^{p-1}$. Since $C_\rho<c$, every displayed
coefficient is positive.

\stage{3. Polynomial coefficients at the tangent point}
Let $W_0=W(v,z;v)$ and $W_1=W_x(v,z;v)$, taking the partial derivative
at fixed $z,v$ before setting $x=v$. For $v>0$,
\[
 W_0=\frac{p_v(v,z)}{\kappa v^d},\qquad
 W_1=\frac{\partial_x p_v(v,z)}{\kappa v^d}-\frac{d}{v}W_0 .
\]
Thus $W_0$ and $W_1$ are polynomials in $z$ of uniformly bounded degree.
Put $Z=z-z_v$. We need the coefficients of $W_0/\eta^2$ and $W_1/\eta$.

In case $\Pcase$ the two integrals in Step~1 give
$G=v^2G^{(1)}-x^2G^{(2)}$ with both fields analytic. Hence
$G(v,z;v)=v^2G_0(z,v)$ and $G_x(v,z;v)=vG_1(z,v)$ with analytic
$G_0,G_1$. Differentiating $W$ gives
\[
 \frac{W_0}{v^2}=Z^\top G_0,\qquad
 \frac{W_1}{v}=Z^\top G_1-v\zeta'(v)^\top G_0 .
\]
Since $G_0(z_v,v)=0$ for $v>0$, this identity persists at zero.
Thus $W_0/\eta^2$ and $W_1/\eta$ extend analytically through $v=0$
and vanish to orders at least two and one, respectively, in $Z$.
In case $\Fcase$ the same conclusions follow from $G(v,z_v;v)=0$
and $\eta=1$.

Evaluate the normalized polynomials at a fixed tensor grid in the
analytic neighborhood with enough nodes in each variable for the
degree bound. Inverting the constant interpolation matrix shows that
all coefficients extend analytically to $v=0$. Taylor's integral
formula in $Z$ and the derivative in Step~1 now give
\[
 W_0=\eta^2 Z^\top C Z,\qquad W_1=\eta Z^\top e,\qquad
 C(0;0)=2M(0,0)\diag(B_j).
\]
Here $C=C^\top$ and $e$ are polynomial in $z$ with coefficients analytic in $v$.

\stage{4. A positive quadratic form}
The numerator in
\[
 \widehat A=\frac{p_v-\kappa x^d(W_0+UW_1)}{U^2}
           =\sum_{i=0}^n x^iv^{n-i}a_i(x,z;v)
\]
has zero remainder on division in $x$ by the monic polynomial $U^2$,
first for $v>0$ by Step~3 and then at $v=0$ by analyticity. Moreover
\[
 \widehat A-A=\kappa x^d\int_0^1(1-s)W_{xx}(v+sU,z;v)\,ds .
\]
The order of this difference in $(x,v)$ is at least $d>n$ in case
$\Fcase$ and $n+d>n$ in case $\Pcase$. Thus, for each $i<n$, the
coefficient of $x^i$ in $\widehat A$ is divisible by $v^{n-i}$, with
$z$ free. Extract those powers and collect the terms divisible by $x^n$
in $x^na_n$. By Step~2 each $a_i$ is positive at the origin, polynomial
in $(x,z)$ and analytic in $v$.

Choose $\tau>e(0;0)^\top C(0;0)^{-1}e(0;0)/4$. By the Schur complement
the following matrix is positive definite at zero,
\[
 H=\begin{pmatrix}\tau&e^\top/2\\e/2&C\end{pmatrix}.
\]
Subtract $\tau x^k$ from $a_m$ in case $\Fcase$ or $\tau x^d$ from $a_0$
in case $\Pcase$. The adjusted fields $\widetilde a_i$ retain their
positive limits, including when $n=0$. Substitution gives
\begin{equation}\label{positive}
 p_v=U^2\sum_{i=0}^n x^iv^{n-i}\widetilde a_i
       +\kappa x^d\begin{pmatrix}U\\\eta Z\end{pmatrix}^{\!\top}
                 H\begin{pmatrix}U\\\eta Z\end{pmatrix}.
\end{equation}
Use $\psi=(x,z)$ in case $\Fcase$ and $\psi=(x,xz)$ in case $\Pcase$.
In the latter case
\[
 \binom{U}{vZ}=
 \begin{pmatrix}1&0\\-z&I\end{pmatrix}
 \bigl(\psi(x,z)-\psi(v,z_v)\bigr).
\]
The corresponding polynomial congruence leaves $H$ unchanged at the
origin. Denote the transformed field by $H_*$.

\stage{5. A fixed list of directions}
Expand the fields in a tensor Bernstein basis $B_\nu$ on $D_h$ of
sufficient spatial degree. After rescaling to the unit cube, the basis
change is fixed. As $h\downarrow0$ all coefficients converge uniformly
for $0\le v\le h$ to the respective field values at zero.

The scalar coefficients are therefore positive. For the matrix coefficients
write $H_*(0,0;0)=PP^\top\succ0$ and take
\[
 \Xi=\{Pe_i\}_i\ \cup\ \{P(e_i\pm e_j):i<j\}.
\]
Differences of the signed outer products recover all off-diagonal
directions before congruence by $P$. Hence the matrices $\xi\xi^\top$
span the symmetric matrices. Give each signed direction weight
$\delta\in(0,1/(2r))$ and each $Pe_i$ weight $1-2r\delta$. The sum of
the weighted outer products is $PP^\top$. The linear map from weights
to symmetric matrices has a linear right inverse, so small perturbations
of $PP^\top$ admit strictly positive weights as well. This covers all
the matrix coefficients for one sufficiently small $h$.

In \eqref{positive} the factors $v^{n-i}$ and $\kappa$ are nonnegative.
The required list consists of
\[
 (g,\pi)=(x^iB_\nu,x)\qquad\text{or}\qquad
 (g,\pi)=(x^dB_\nu,\xi^\top\psi),\quad \xi\in\Xi .\qedhere
\]
\end{proof}

\stage{Degree bounds}
Let $D_*$ bound the spatial degrees of all entries of $M,Ma,xMa,MF$
and $M\Phi_{j,\epsilon}$. The interpolation subtraction has degree at most
$D_*+d+1$, and the congruence costs at most two further degrees. It suffices
to take
\[
 \begin{aligned}
 s&=D_*+d+k+n+4 &&\text{in each Bernstein variable},\\
 D_{\rm mom}&=(r+1)s+\max(d,n)+4 &&\text{for the moments of }\cL .
 \end{aligned}
\]
The tensor basis alone can have $(s+1)^{r+1}$ elements.

\Needspace{12\baselineskip}
\begin{exmp}[A sharp pole threshold]
For an integer $p\ge1$ and small $x>0$, consider
\[
 f(x)=\left(e^x-\sum_{i=0}^{p-1}\frac{x^i}{i!}\right)^{-1}
      \sim p!\,x^{-p}.
\]
Here $K>0$ near zero and $S=-e^xf^2$. Thus \eqref{criterion} becomes
\[
 \underbrace{-2p}_{\ord_0 S}\ \ge\
 \underbrace{-p-2}_{\ord_0 K}
 \qquad\Longleftrightarrow\qquad p\in\{1,2\}.
\]
The pole itself lies outside the domain.
\end{exmp}
\section{Lifts on rays and exact assembly}\label{sec:tails}

A cover by bounded intervals need not have a finite subcover on a ray.
The next result supplies a single lift for each infinite end.

\begin{prop}[Eventual convexity]\label{ray}
If a quotient of real exponential polynomials is defined and convex on a
right ray, its epigraph has a finite exponential cone lift on some right
ray. Reflection gives the corresponding result on a left ray.
\end{prop}

The case $f\equiv0$ is immediate. Otherwise write $f=P/Q$ and collect
equal rates. Let $a,b$ be the largest rates in $P,Q$ with nonzero
polynomial coefficients $p_a,q_b$. Set $r=p_a/q_b$ and write
\[
 P=e^{at}p_a(1+u),\qquad Q=e^{bt}q_b(1+w).
\]
Choose $\gamma>0$ smaller than the gap between each lower rate and
the leading rate of its polynomial. If both polynomials have a single
rate, any $\gamma>0$ will do. Each term in $u,w$ is a rational function
times an exponential with decay rate greater than $\gamma$.
Differentiating each term gives
\[
 u^{(j)},\,w^{(j)}=O(e^{-\gamma t})\qquad (j=0,1,2).
\]
The same estimates hold for $E_0=(u-w)/(1+w)$ because $1+w$ stays
bounded away from zero. We obtain
\[
 f=e^{(a-b)t}r(1+E_0).
\]
For $a\ne b$, using $r'/r=O(t^{-1})$ and $r''/r=O(t^{-2})$ gives
\[
 \frac{f''}{f}=(a-b)^2+O(t^{-1}).
\]
For $a=b$ and $r$ nonaffine, $(f-r)''=(rE_0)''=O(e^{-\gamma t/2})$,
whereas $r''\sim c t^m$ for some $c\ne0$ and $m\in\mathbb Z$.
Hence $f''\sim r''$. In this case we will need to handle an
exponentially small correction of either sign.

We use Scheiderer's lifts by order-two PSD blocks for closed convex
semialgebraic sets in the plane \cite[Theorem~0.1]{plane} and for closed convex hulls
of semialgebraic curves in $\R^3$ \cite[Theorem 1.3 and Corollary 1.4]{curve}.
Section~\ref{sec:cones} converts these blocks to exponential cones and
allows strict domain restrictions.

\subsection{A positive factor times one exponential}\label{sec:one}

Call $A=\prod_i h_i^{a_i}$ a \emph{prefactor} if each $h_i$ is rational
and positive on a ray and $a_i\in\R$. It is a real power of $t$ times a
positive analytic unit in $1/t$. For $c\ne0$ set
\[
 \theta=\tfrac12\operatorname{sgn}(c),\quad p=1+\theta,\quad
 \phi_0=t^\theta,\quad V=ct^p.
\]
Our first goal is a lift for $G$ in the identity
\[
 Ae^{ct}=\phi_0\exp(G/\phi_0),\qquad G=V+\phi_0\log(A/\phi_0).
\]

\stage{Entropy representation}
Write $\log(A/\phi_0)=\sum_{i=1}^s d_i\log h_i$ with $d_i\ne0$, including
$t$ if needed. For $h_i\sim C_it^{m_i}$ choose small rational
$\epsilon_i$ of the sign of $d_i$ so that
\[
 k_i=d_i/\epsilon_i>0,\quad
 M_i=\phi_0 h_i^{-\epsilon_i},\quad
 |\beta_i|=|\theta-m_i\epsilon_i|\le 3/4 .
\]
Closed relative entropy $D(B,M)$ equals $B\log(B/M)$ on positive inputs.
Thus
\[
 G=V+\sum_{i=1}^s k_i D(\phi_0,M_i),\qquad
 d\ge D(B,M)\ \Longleftrightarrow\ (-d,B,M)\in E .
\]
For the semialgebraic functions $\phi_0$ and $\phi_i=M_i$ $(i>0)$, the entropy
sum has a homogeneous supporting form at $v$ with coefficients
\[
 A_0(v)=\sum_i k_i\bigl[1+\log(\phi_0(v)/M_i(v))\bigr],\qquad
 A_i(v)=-k_i \phi_0(v)/M_i(v)\quad(i>0).
\]

\stage{A uniform tangent bound}
For $u=t/v$ let
\[
 \begin{aligned}
 R_S(t,v)&=S(t)-S(v)-S'(v)(t-v),\\
 d_p(u)&=|u^p-1-p(u-1)|,\qquad R_V=|c|v^p d_p(u).
 \end{aligned}
\]
If $\phi_i$ has leading power $\beta$, then
$|\phi_i^{(j)}(t)|\le Ct^{\beta-j}$ for $j=0,1,2$. We claim that
\[
 |R_{\phi_i}|\le C v^\beta d_p(u)(1+u^{-3/4}).
\]
Indeed, $d_p$ is bounded below by a positive constant times
\[
 \begin{cases}
  1,           &0<u<1/2,\\
  (u-1)^2,     &1/2\le u\le 2,\\
  u,           &u>2 .
 \end{cases}
\]
Use Taylor's theorem in the middle range and $|\beta|\le3/4$ in the
outer ranges. Since $A_0=O(1+\log v)$ and
$A_i=O(v^{\theta-\beta_i})$ for $i>0$, for $t,v\ge T\ge1$, $t\ne v$,
\[
 \frac{|A_i(v)R_{\phi_i}|}{R_V}
 \le C\,\frac{1+\log v}{v}\bigl(1+(v/T)^{3/4}\bigr)
 =O(T^{-7/8}).
\]
The estimate uses $1+\log v\le9v^{1/8}$ and is uniform even as
$t/v\downarrow0$. Choose $T$ so that every ratio is at most $1/(s+1)$.

\stage{Independent convex combinations}
With the same $t$ in each constraint, impose
\[
 (t,V_i,B_i)\in\overline{\conv}
 \bigl\{(w,V(w)/(s+1),\phi_i(w)):w\ge T\bigr\},
 \qquad 0\le i\le s .
\]
Each parameterized set is semialgebraic since the powers in $V$
and $\phi_i$ are rational. Its first coordinate gives dimension one, and the
three-dimensional curve theorem applies to its closed convex hull
even on this unbounded ray. The bound just proved
places $V_i+A_i(v)B_i$ above the tangent of $V/(s+1)+A_i(v)\phi_i$
at $v$, first on the curve and hence on its closed convex hull.
Summing and using the entropy support gives
\[
 y_G\ge\sum_{i=0}^s V_i+\sum_{i=1}^s k_i D(B_0,B_i)
 \ \Longrightarrow\ y_G\ge G(v)+G'(v)(t-v).
\]
Taking $v=t$ proves the lower bound. The actual curve points attain it.

\stage{The final perspective}
Enlarge $T$ and impose $(X,Y,y)\in E$ with the indicated bounds,
\[
 \begin{array}{@{}c c l l@{}}
 \toprule
   &\text{On the ray}&\text{Bounds on }X&\text{Bounds on }Y\\
 \midrule
 c>0&G/\phi_0\ge1& X\ge G&0<Y\le \phi_0\\
 c<0&G<0    & G\le X\le0&Y\ge \phi_0\\
 \bottomrule
 \end{array}
\]
The bounds involving $\phi_0=t^{\pm1/2}$ have planar lifts. The perspective
$Ye^{X/Y}$ increases in $X$, and its $Y$-derivative is
$e^{X/Y}(1-X/Y)$. In both rows its minimum is attained at $(G,\phi_0)$.

\Needspace{9\baselineskip}
\subsection{Signed sums and quotients with unequal leading rates}\label{sec:two}

\stage{Sublinear prefactors}
We first lift the hypograph of a prefactor $Y$ of leading power $p_0\in(0,1)$.
Write $Y=t^{p_0}\prod_i r_i^{a_i}$ with rational units $r_i$ positive
at infinity, omitting zero powers. Choose signed integers $n_i$ so that
\[
 w_i=a_i/n_i>0,\qquad s_0=\sum_i w_i<1,\qquad
 d=\frac{p_0-s_0/2}{1-s_0}\in(0,1).
\]
This is possible by increasing $|n_i|$. Set
\[
 J_i=t^{1/2}r_i^{n_i},\qquad Y=(t^d)^{1-s_0}\prod_i J_i^{w_i}.
\]
Each $J_i$ is positive and semialgebraic, with
$J_i''\sim-C_i t^{-3/2}/4$ for $J_i\sim C_i\sqrt t$. Use the planar
theorem on a sufficiently far closed ray to impose $0\le u_i\le J_i$.
The exponent $d$ may be irrational. Apply the weighted geometric mean
of Section~\ref{sec:cones} to $t,1,u_1,\ldots,u_s$ with weights
\[
 (1-s_0)d,\quad (1-s_0)(1-d),\quad w_1,\ldots,w_s ,
\]
where $s$ is the number of factors. Monotonicity and the feasible choice
$u_i=J_i$ give exactly the hypograph of $Y$.

\stage{Two distinct rates}
Take $F=Ae^{at}+\delta Be^{bt}$ with $a>b$, $a\ne0$, $\delta=\pm1$
and positive prefactors. For an integer $n$ of the sign of $a$ put
\[
 \rho=\frac{a-b}{n},\qquad W=e^{\rho t}(A/B)^{1/n},\qquad
 D_0=A^{-b/(a-b)}B^{a/(a-b)} .
\]
The lower rate now appears in a single decaying term,
\[
 F=D_0 W^{a/\rho}(1+\delta W^{-n}),\qquad W^{-n}\longrightarrow0.
\]
Choose an integer $L\ge2$ so $Y=t^{1/2}D_0^{1/L}$ has leading power in
$(0,1)$, then increase $|n|$ until $\nu=a/(\rho L)>1$. The preceding
construction lifts the hypograph of $Y$. Section~\ref{sec:one} lifts
the epigraph of $X=YW$, since $Y(A/B)^{1/n}$ is a prefactor.

Near $w=\infty$ or $0$, take $m\in\Q$ with
$\max(1,\nu/2)<m<(\nu+1)/2$ and set
\[
 \begin{aligned}
 J(w)&=w^m(1+\delta w^{-n})^{1/(2L)},& s&=2m-\nu\in(0,1),\\
 H(w)&=w^\nu(1+\delta w^{-n})^{1/L},& H(w)&=J(w)^2/w^s.
 \end{aligned}
\]
Since $J''\sim m(m-1)w^{m-2}$, $J$ is positive and convex there.
It is semialgebraic because $m$ is rational. Use the planar theorem for
its epigraph, taking the continuous extension at zero and then imposing
$w>0$ when $W\to0$. For $H$ impose
\[
 u\ge J(w),\qquad 0<v\le w^s,\qquad u^2\le v z_1 .
\]
Use the geometric mean of $w$ and $1$ with weights $s,1-s$ for the
middle bound. The least $z_1$ is $H(w)$, attained at $u=J(w)$ and $v=w^s$.

Since $wH'/H\to\nu>1$, $H(w)/w$ increases near this end. Homogenize
at $0<q\le Y$, keeping $x/q$ in this interval. In particular, an upper
cutoff $w_{\max}$ near zero gives $x\le w_{\max}q$. For $x\ge X$ we
have $x/q\ge X/Y=W$, so
\[
 z\ge qH(x/q)
   =x\,\frac{H(x/q)}{x/q}
   \ge YH(W)=t^{1/2}F^{1/L}.
\]
Equality holds at $(x,q)=(X,Y)$. Finish with $y\ge0$ and
$z\le y^{1/L}t^{1/2}1^{1/2-1/L}$, omitting the last factor for $L=2$.
This also covers two decaying rates.

\stage{Signed sums}
Combine equal rates and discard zero coefficients. In the sums below
the coefficients are rational functions times a common positive
prefactor, so the signs stabilize on a ray. If the leading coefficient
is eventually positive and the leading rate is nonzero, split the leading
term into positive shares, one for each lower term. Add the resulting
two-rate epigraphs at the same $t$, taking a common ray on which all
constructions apply. Each term attains its boundary. If there is only
one term, Section~\ref{sec:one} suffices.

\stage{Quotients}
Suppose $\lambda=a-b\ne0$. By the derivative estimates at the start of
Section~\ref{sec:tails}, $f''/f\to\lambda^2>0$, so eventual convexity
forces $f>0$ on a ray. The following construction works for every
eventually positive quotient with $\lambda\ne0$. Orient both leading
coefficients positively and normalize
\[
 P_0=e^{-at}P/p_a,\qquad Q_0=e^{-bt}Q/q_b .
\]
Choose $0<\epsilon<\gamma$ with $\gamma$ as above. Then
$P_0,Q_0=1+o(e^{-\epsilon t})$. The factor $1-e^{-\epsilon t}$
cancels in the quotient
\[
 \begin{aligned}
 A&=e^{\lambda t/2}\sqrt{p_a/q_b}\,P_0(1-e^{-\epsilon t}),\\
 B&=P_0Q_0(1-e^{-\epsilon t})^2,
 \end{aligned}
 \qquad f=\frac{A^2}{B}.
\]
Both inputs are eventually positive and $1-B\sim2e^{-\epsilon t}$.
The leading rates of $A$ and $1-B$ are $\lambda/2$ and $-\epsilon$,
respectively. The signed sums therefore give both epigraphs. Thus on a ray
\[
 y\ge f(t)\ \Longleftrightarrow\
 \exists\,u,v:\quad u\ge A,\quad 0<v\le B,\quad u^2\le yv .
\]

\subsection{Quotients with equal leading rates}

When $a=b$, subtracting $p_a/q_b$ leaves an exponentially small
correction. The main difficulty is a correction of negative sign.

\begin{lem}[A negative exponential correction]\label{neg}
On $t\ge16$, the epigraph of $R_0(t)=t^{-1}-e^{-t}$ has a lift with
fourteen order-two PSD blocks and one exponential block, besides
affine constraints.
\end{lem}

\begin{proof}
Set $h=1/16$. On $[0,h]^2$ define
\[
 J=z^2-z^4w,\qquad \Phi=(1+w)(z^2w,z^3w,1).
\]
For a linear functional on polynomials of bidegree at most $(6,3)$ impose
\[
 \cL(1)=t,\quad \cL(z)=1,\quad y\ge\cL(J),\quad \cL(\Phi)\in E .
\]
For each $\pi$ below impose the PSD constraint of Section~\ref{sec:model}
for every tensor Bernstein basis polynomial $g$ on $[0,h]^2$ of the
indicated bidegree.
\[
 \begin{array}{@{}lcc@{}}
 \toprule
 \pi & \text{Bidegree of the basis} & \text{Number of blocks}\\
 \midrule
 z       &(2,1)&6\\
 z^2w    &(1,1)&4\\
 z-z^2w  &(1,1)&4\\
 \bottomrule
 \end{array}
\]
This gives $6+4+4=14$ blocks. The products $g$, $g\pi$ and $g\pi^2$
all lie in the stated moment space. For $v=1/t$, the choice
\[
 k=k(v)=e^{-1/v}/v^3,\qquad \cL(P)=tP(v,k)
\]
attains the boundary. Indeed $k$ increases up to $h$ and $k(h)<h$
since $e^{16}>2^{16}$. Also $v^3 k e^{1/v}=1$, so $\cL(\Phi)$ lies
on the exponential boundary and $\cL(J)=t(v^2-v^4k)=R_0(t)$.

\stage{The supporting inequality}
For any anchor $0<v\le h$, take $k=k(v)$ and set
\[
 j=v^2-v^4k,\quad j'=2v-(v^3+v^2)k,\quad
 d_v=\frac{(-v,1-v,v^4k)}{1+k}\in E^* .
\]
The vector $d_v$ is a positive multiple of the normal at $1/v$. Write
\[
 U=z-v,\qquad W=z^2w-v^2k,\qquad \Delta=k(z+v).
\]
With $D_1=z^2+zv+v^2+z+v$ and $D_2=v^2+2vz+3z^2$ put
\[
 \begin{aligned}
 A&=1+k-(1+k)kD_1-(w-k)kD_2,\\
 b&=-\tfrac12\bigl[(1+z)(1+w)+(1-3z)k\bigr],\\
 C_1&=A-2b\Delta+\Delta^2+b-\Delta,\qquad
 C_2=1+b-\Delta,\qquad C_3=-b+\Delta .
 \end{aligned}
\]
Expansion gives
\begin{equation}\label{prototype}
 (1+k)\bigl[J-j-j'U-\langle d_v,\Phi\rangle\bigr]
 =C_1U^2+C_2W^2+C_3(U-W)^2 .
\end{equation}
To check the identity, write the right side as
$AU^2+2bU(W-\Delta U)+(W-\Delta U)^2$ and use $W-\Delta U=z^2(w-k)$.

\stage{Coefficient signs}
Fix $v$ and $k=k(v)$. Both $C_2$ and $C_3$ have bidegree at most
$(1,1)$ in $(z,w)$. Their four Bernstein coefficients in this degree
are their corner values. On the entire box we have
\[
 0\le\Delta\le2h^2,\qquad
 0\le-b\le\tfrac12\bigl[(1+h)^2+h\bigr]<0.60 .
\]
Thus the coefficients of $C_2$ are at least $1-0.60-2h^2>0$ and
those of $C_3$ are nonnegative.

For $C_1$ use bidegree $(2,1)$. The Bernstein product formula expresses
each product coefficient as a convex combination of products of
coefficients, and degree elevation preserves coefficient bounds.
In degree two in $z$, the coefficients of $D_1$ and $D_2$ lie in
$[0,3h^2+2h]$ and $[0,6h^2]$, respectively. Since $|w-k|\le h$ at the
two ends of the $w$ interval, we get coefficientwise
\[
 A\ge 1-(1+h)h(3h^2+2h)-6h^4>0.98 .
\]
Multiplying $-b$ in degree $(1,1)$ by $\Delta$ in degree $(1,0)$
shows that $-2b\Delta$ has nonnegative coefficients, as does $\Delta^2$.
Hence the coefficients of $C_1$ are at least $0.98-0.60-2h^2>0$.

The differences $\pi(z,w)-\pi(v,k)$ in the three rows are $U$, $W$
and $U-W$. Testing each block on $(-\pi(v,k),1)$ therefore gives a
nonnegative value of $\cL$ on the corresponding weighted square.
Applying $\cL$ to \eqref{prototype} and using
$\langle d_v,\cL(\Phi)\rangle\ge0$ gives $y\ge tj+j'(1-tv)$.
At $v=1/t$ this is the desired bound.
\end{proof}

\begin{proof}[Completion of the proof of Proposition~\ref{ray}]
Let $a=b$ and $r=p_a/q_b$. If $f=r$, use the planar theorem.
Otherwise the top rate cancels in the numerator of
$f-r=(q_bP-p_aQ)/(q_bQ)$, so this quotient has strictly negative
leading rate difference. When $r$ is affine, $f-r$ is convex and
therefore eventually positive by Section~\ref{sec:two}. When $r$ is
nonaffine, $f''\sim r''$ gives $r''>0$ eventually. For a positive
correction add the planar epigraph of $r$ and the epigraph of $f-r$
from Section~\ref{sec:two} at the same $t$.

In the remaining case
\[
 f=r-H,\qquad H\sim Ct^m e^{-\lambda t},\qquad C,\lambda>0.
\]
Choose an integer $k\ge1$ so large that $k(k+1)t^{-k-2}=o(r'')$
and fix $0<\epsilon<\lambda$. By Lemma~\ref{neg},
\[
 R=\epsilon R_0(\epsilon t)=t^{-1}-\epsilon e^{-\epsilon t}
\]
is positive with a lifted epigraph on $t\ge16/\epsilon$. To lift $R^k$,
impose $u\ge R$ and use the planar epigraph of $u^k$ on $u\ge0$.
Monotonicity gives equality at $u=R$. Now split
\[
 f=(r-t^{-k})+R^k+\bigl[t^{-k}-R^k-H\bigr].
\]
The first term is rational and eventually convex. For the last term,
\[
 t^{-k}-R^k-H
 =\sum_{j=1}^k(-1)^{j+1}\binom{k}{j}
     \epsilon^j t^{j-k}e^{-j\epsilon t}-H .
\]
Putting the right side over a common denominator gives a quotient of
exponential polynomials. Since $\epsilon<\lambda$, the $j=1$ term
dominates, with leading rate difference $-\epsilon$ and positive
coefficient $k\epsilon t^{1-k}$. The construction for eventually
positive quotients in Section~\ref{sec:two} applies.
\end{proof}

\subsection{Exact assembly}

\begin{proof}[Proof of Theorem~\ref{lift}]
Section~\ref{sec:necessary} proves (i)$\Rightarrow$(ii), and
(iii)$\Rightarrow$(i) is immediate. Assume (ii) and take $f$ nonaffine,
the affine case being elementary.

Use Proposition~\ref{ray} at infinite ends and Section~\ref{sec:finite}
at finite endpoints, preserving their inclusion in $I$. Remove relative
open neighborhoods of the ends covered by these pieces. The remainder
is compact. At each remaining point the two one-sided pieces include
the center and cover a neighborhood. A finite subcover by these
neighborhoods gives, together with the end pieces, finitely many
epigraphs $C_i$ with
\[
 \epi_I f=\bigcup_i C_i=\conv\Bigl(\bigcup_i C_i\Bigr).
\]
Encode strict inequalities by cone blocks before homogenizing. For
$\lambda_i\ge0$ replace each constraint $A_i u_i+b_i\in K_i$ by
$A_i\widehat u_i+\lambda_i b_i\in K_i$ and each visible map
$P_i u_i+q_i$ by $Z_i=P_i\widehat u_i+\lambda_i q_i$. Scale the
constant terms in affine equalities in the same way. With free
$w_{ij}$ impose
\[
 \sum_i\lambda_i=1,\qquad
 (t,y)=\sum_i Z_i,\qquad
 \begin{pmatrix}\lambda_i&Z_{ij}\\Z_{ij}&w_{ij}\end{pmatrix}\succeq0 .
\]
Positive weights give $Z_i/\lambda_i\in C_i$. Zero weights force $Z_i=0$
and allow all auxiliaries to vanish. Thus the projection preserves open
ends. Section~\ref{sec:cones} eliminates the order-two blocks.
\end{proof}

\Needspace{12\baselineskip}
\section{Applications to convex optimization}\label{sec:apps}

Can an active constraint restore an exact lift? We examine two budget
equalities and a conservation law.

\subsection{Allocating observation time to two Poisson processes}\label{sec:poisson}

Two observations share a time budget $B$. Observation $i$ lasts $t_i$
time units and incurs a penalty $w_i>0$ if its count is at most
$m_i\in\mathbb Z_{\ge1}$. For rate $\lambda_i>0$ the mean count is
$z=\lambda_i t_i$, and the shortfall probability is \cite{nist}
\[
 p_m(z)=\Pr\{\operatorname{Poisson}(z)\le m\}
       =e^{-z}\sum_{k=0}^m\frac{z^k}{k!}.
\]
Let $a_i=m_i/\lambda_i$ and $B>a_1+a_2$. We compare the expected penalty
on the feasible triangle $T$ and its budget edge $H$,
\[
 \begin{aligned}
 P(t)&=w_1p_{m_1}(\lambda_1t_1)+w_2p_{m_2}(\lambda_2t_2),\\
 T&=\{t:t_i\ge a_i,\ t_1+t_2\le B\},\qquad
 H=\{t\in T:t_1+t_2=B\}.
 \end{aligned}
\]

\begin{prop}[The effect of an active budget]\label{poisson}
We have $\min_T P=\min_H P$. The epigraph has no mixed lift on $T$ and
a finite exponential cone lift on $H$.
\end{prop}

\begin{proof}
For $z>0$,
\[
 p_m'(z)=-e^{-z}\frac{z^m}{m!},\qquad
 p_m''(z)=e^{-z}\frac{z^{m-1}(z-m)}{m!}.
\]
Both penalties decrease strictly, so every optimum spends the full budget.

\stage{The triangle}
On $t_2=a_2$ the first variable ranges over $[a_1,B-a_2]$.
For $X=e^{-\lambda_1t_1}$ the curvature and sensitivity at the left endpoint
satisfy
\[
 K(a_1)=w_1\lambda_1^2p_{m_1}''(m_1)=0,\qquad
 S(a_1)=w_1p_{m_1}(m_1)>0 .
\]
Theorem~\ref{lift} excludes a mixed lift of this section and hence of
the epigraph over $T$.

\stage{The active edge}
Set $P_H(t_1)=P(t_1,B-t_1)$. Now
\[
 P_H''(t_1)=
 w_1\lambda_1^2p_{m_1}''(\lambda_1t_1)
 +w_2\lambda_2^2p_{m_2}''(\lambda_2(B-t_1))>0 .
\]
Both terms are nonnegative and cannot vanish together since $B>a_1+a_2$.
The exponential polynomial $P_H$ has bounded sensitivities on this closed
interval. Apply Theorem~\ref{lift} and restore $t_2$ by an affine equation.
\end{proof}

The restriction preserves every optimizer. On the full triangle,
Corollary~\ref{regular} gives a lift for the modified objective
$P+\varepsilon(t_1^2+t_2^2)$, $\varepsilon>0$, by treating each summand separately.

\Needspace{9\baselineskip}
\subsection{Heat-exchanger sizing}\label{sec:heat}

In a counterflow heat exchanger let $x,y>0$ be the terminal temperature
differences. At fixed duty $Q>0$ and heat-transfer coefficient $U>0$,
the logarithmic mean and required area are
\[
 L(x,y)=
 \begin{cases}
 (x-y)/(\log x-\log y),&x\ne y,\\
 x,&x=y,
 \end{cases}
 \qquad S(x,y)=\frac{Q}{U L(x,y)} .
\]
A power law in area contributes a multiple of $L^{-\beta}$, $\beta>0$,
to network cost \cite{mistry}. The link to \eqref{gdef} appears on the
section $t=x-y>0$,
\begin{equation}\label{lmslice}
 L(y+t,y)\ge1\quad\Longleftrightarrow\quad
 \log(1+t/y)\le t\quad\Longleftrightarrow\quad y\ge g(t).
\end{equation}
Friberg \cite{friberg19} observed that the perspective of $g$ gives the
reverse construction. The domain determines when this is possible.

\begin{prop}[Admissible domains]\label{lm}
Let $\beta>0$ and $\Delta=\{x=y\}$. The same criterion for a finite mixed
lift applies to all three sets
\[
 w\le L(x,y),\qquad t\ge L(x,y)^{-\beta},\qquad
 t\ge j^2/L(x,y)\quad(j\in\R).
\]
\begin{enumerate}
\item On a sector $\log(x/y)\in J$ for a nonempty interval $J$, the
criterion is $0\notin\overline J$ or $J=\{0\}$.
\item On a nonempty compact polytope $D\subset\R_{++}^2$, the criterion
is $D\cap\Delta=\varnothing$ or $D\subseteq\Delta$.
\end{enumerate}
In each affirmative case exponential cones alone suffice.
\end{prop}

The proof is in Appendix~\ref{app:domains}. A single point of contact
with the diagonal can change the answer,
\[
 \begin{aligned}
 ([10,19]\times[20,30])\cap\Delta&=\varnothing
   &&\Longrightarrow\quad\text{all three lifts exist},\\
 ([10,20]\times[20,30])\cap\Delta&=\{(20,20)\}
   &&\Longrightarrow\quad\text{none exists}.
 \end{aligned}
\]

Take $Q=600\,\mathrm{kW}$ and
$U=0.6\,\mathrm{kW}\,\mathrm{m}^{-2}\mathrm{K}^{-1}$ with differences in
kelvins. An illustrative budget gives
\begin{equation}\label{design}
 S_*=\min\left\{\frac{1000}{L(x,y)}:x,y\ge1,\ x+4y\le100\right\}.
\end{equation}
Even the active segment contains $(20,20)$ and off-diagonal points.
The obstruction persists. At level $k=5$, the second-order cone bounds
of Appendix~\ref{app:estimates} give
\[
 35.645017\ \mathrm{m}^2\le S_*\le35.645019\ \mathrm{m}^2 .
\]
A feasible design gives the upper bound. The lower bound holds throughout
the budget set.

\Needspace{12\baselineskip}
\subsection{Discrete transport under mass conservation}\label{sec:transport}

For an edge with densities $x,y$ and signed flux $j$, the action density
for logarithmic-mean mobility is $j^2/L(x,y)$
\cite[Definition~2.2, (4)--(5)]{erbar}.
Proposition~\ref{lm} treats a free flux. Conservation couples the fluxes,
so the sum requires a separate argument.

Consider two vertices, two unit time steps and total mass one. Prescribe
successive masses $a,u,b$ at the first vertex, with $a=1/4$, $b=3/4$ and
$a\le u\le b$. Conservation and midpoint evaluation give
\[
 \begin{aligned}
 j_0&=u-a,& x_0&=(a+u)/2,\\
 j_1&=b-u,& x_1&=(u+b)/2.
 \end{aligned}
\]
Counting the undirected edge once with unit weight, the action is
\begin{equation}\label{twostep}
 F(u)=\frac{j_0^2}{L(x_0,1-x_0)}+\frac{j_1^2}{L(x_1,1-x_1)} .
\end{equation}

\begin{prop}[A two-step action]\label{fluxprop}
The minimum of $F$ is $\tfrac12\log(5/3)$, attained at $u=1/2$.
Its epigraph on $[a,b]$ has no mixed lift.
\end{prop}
\begin{proof}
Each term is an affine restriction of the convex edge cost.
The reflection $u\mapsto1-u$ interchanges them. Thus
\[
 F(u)=\frac{F(u)+F(1-u)}2\ge F(1/2)
 =\frac{1}{8L(3/8,5/8)}=\frac12\log(5/3).
\]

To test liftability, set $v=b-u$ and $\ell_i=\log(x_i/(1-x_i))$.
The two terms of the action become
\[
 F(b-v)=\sum_{i=0}^1\frac{j_i^2}{2x_i-1}\ell_i,\qquad
 2x_0-1=-v,\quad 2x_1-1=1/2-v .
\]
Both $e^{\ell_i}$ and the coefficients of $\ell_i$ are rational in $v$.
Thus $\dd\ell_i=-\omega_{\ell_i}$ by Section~\ref{sec:slack}, and
\[
 \dd\bigl(F(b-v)\bigr)
 =\frac{(1/2-v)^2}{v}\,\omega_{\ell_0}
  -\frac{v^2}{1/2-v}\,\omega_{\ell_1}.
\]
As $v\downarrow0$ the first coefficient diverges and the second tends
to zero. Yet $\ell_0'(0)=-2$ and both summands of \eqref{twostep}
extend analytically across zero. This contradicts the coefficient bound
of Proposition~\ref{seg}.
\end{proof}

For this finite model Proposition~\ref{bounds} yields, at $k=2$,
\[
 0.25541278<\min_{a\le u\le b}F(u)<0.25541291 .
\]

The three restrictions leave different boundary curves. The Poisson
objective acquires strictly positive curvature along the budget edge.
In sizing and transport a singular coefficient survives on a feasible
segment.

\clearpage
\appendix
\section{Proof of the domain classification}\label{app:domains}

The integral identity
\[
 L(x,y)=\int_0^1 x^\theta y^{1-\theta}\,d\theta
\]
gives concavity. Both $L^{-\beta}$ and $j^2/L$ are convex by composition
with convex functions nonincreasing in the positive denominator.

\begin{lem}\label{ratio}
The epigraph of $g$ in \eqref{gdef} on a nondegenerate interval $J$ admits
a mixed lift exactly when $0\notin\overline J$.
\end{lem}
\begin{proof}
For $t>0$ write
\[
 g''(t)=\frac{e^t H(t)}{(e^t-1)^3},\qquad H(t)=(t-2)e^t+t+2.
\]
Since $H(0)=H'(0)=0$ and $H''(t)=te^t>0$, we have $g''(t)>0$.
The identity $g(-t)=g(t)+t$ gives positivity on the negative ray.
Away from zero the sensitivity is analytic. At zero the expansion in
Section~\ref{sec:consequences} violates \eqref{criterion} from either
side. Apply Theorem~\ref{lift}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{lm}\textup{(i)}]
Suppose $(0,b)\subseteq J$ for some $b>0$. Each model has a section
that imposes $L\ge1$. Fix $w=1$ in the hypograph, $t=1$ for the
reciprocal power, or $j=t=1$ for the flux cost. With $u=x-y\in(0,b)$,
\eqref{lmslice} gives
\[
 L\ge1\ \Longleftrightarrow\ y\ge g(u),\qquad
 0<\log(x/y)\le u<b .
\]
The sector condition is automatic on this section. Its image is exactly
$\epi_{(0,b)}g$, excluded by Lemma~\ref{ratio}. In the closed
three-variable perspective cone of \cite{friberg19}, setting the scale
to one and restricting the argument to $(0,b)$ gives the same epigraph
by continuity at positive scale. This excludes a mixed lift of that
cone as well. Interchanging $x,y$ treats approach from below.

\stage{Sectors separated from zero}
Suppose $\inf J>0$. Enforce the sector by linear inequalities, strict
at excluded finite ends. The epigraph of $g$ on $J$ has an exponential
cone lift by Lemma~\ref{ratio} and Theorem~\ref{lift}. For a singleton
use the constant value. Homogenizing at scale $s>0$ gives
\begin{equation}\label{homog}
 (x-y)/s\in J,\qquad y\ge s\,g((x-y)/s).
\end{equation}
The inequality gives $s\le L(x,y)$. Since $\frac{x-y}{L(x,y)}=\log(x/y)\in J$,
the maximum is attained even on an open sector. Append the corresponding
constraint
\[
 \begin{array}{@{}ll@{}}
 \toprule
 \text{Quantity}&\text{Constraint at scale }s\\
 \midrule
 L &w\le s\\
 L^{-\beta}&(p,1,t),(q,1,s)\in E,\qquad p+\beta q\ge0\\
 j^2/L &j^2\le ts,\qquad t\ge0\\
 \bottomrule
 \end{array}
\]
The middle row is equivalent to $ts^\beta\ge1$. Each row is weakest at
$s=L(x,y)$. Reflection covers $\sup J<0$, and on the diagonal take $s=x=y$.
\end{proof}

\Needspace{9\baselineskip}
\begin{proof}[Proof of Proposition~\ref{lm}\textup{(ii)}]
A compact polytope disjoint from $\Delta$ lies in one sector separated
from it. Intersect the preceding lifts with the polytope. On a polytope
contained in $\Delta$, take $s=x=y$.

Otherwise join a diagonal point to an off-diagonal point. After
interchanging coordinates if necessary, write the segment as
\[
 x=c+au,\quad y=c+bu,\quad 0<u<h,\quad c>0,\quad\gamma=a-b>0.
\]
The functions
\[
 \ell=\log(x/y)=\frac{\gamma}{c}u+O(u^2),\qquad
 m=\log\frac{\ell}{\gamma u}
\]
extend analytically to zero. Since $e^\ell=x/y$ is rational in $u$,
\[
 \dd\ell=-\omega_\ell,\qquad
 \dd m=-\omega_m-\frac{1}{\ell}\omega_\ell .
\]
For $F=L(x,y)^{-\beta}=e^{\beta m}$ we obtain
\begin{equation}\label{segdiff}
 \dd F=F\omega_{\beta m}-\beta F\omega_m
                  -\frac{\beta F}{\ell}\omega_\ell .
\end{equation}
The first two coefficients remain bounded, whereas
\[
 -\frac{\beta F}{\ell}\sim-\frac{\beta c^{1-\beta}}{\gamma u},
 \qquad \ell'(0)=\frac{\gamma}{c}\ne0,\qquad F''=O(1).
\]
This contradicts Proposition~\ref{seg} for every real $\beta>0$,
regardless of rational dependence between $m$ and $\beta m$.

For the hypograph the same contradiction follows from
\[
 F=-L=-\gamma u/\ell,\qquad
 \dd F=-\frac{\gamma u}{\ell^2}\omega_\ell .
\]
For the flux cost fix $j=1$ and use $\beta=1$.
\end{proof}

Only the positive direction needs compactness and the polyhedral
description. Any convex domain containing a positive diagonal point
and an off-diagonal point contains such a segment. Deleting the
diagonal endpoint still leaves the obstruction.

\Needspace{13\baselineskip}
\section{Second-order cone bounds and numerical certificates}\label{app:estimates}

Fawzi, Saunderson and Parrilo \cite{fsp} studied semidefinite
approximations of the logarithmic mean. We bound the relative gap in
Sections~\ref{sec:heat} and~\ref{sec:transport}.

Start at $(X_0,Y_0)=(x,y)$ and iterate
\begin{equation}\label{iteration}
 A_i=\frac{X_i+Y_i}{2},\quad G_i=\sqrt{X_iY_i},\quad
 (X_{i+1},Y_{i+1})=\left(\frac{X_i+G_i}{2},\frac{Y_i+G_i}{2}\right).
\end{equation}
This classical iteration preserves $L$
(see \cite[Theorem~2(v)]{kahlig} at parameter $1/2$ and
\cite[(28)]{fsp}), since
\[
 X_{i+1}-Y_{i+1}=\frac{X_i-Y_i}{2},\qquad
 \log\frac{X_{i+1}}{Y_{i+1}}=\frac12\log\frac{X_i}{Y_i}.
\]
At level $k$ use the Chen approximation \cite{chen} and a weighted
arithmetic mean,
\[
 D_k=(A_kG_k^2)^{1/3},\qquad B_k=(A_k+2G_k)/3 .
\]

\begin{prop}[Relative gap and cone counts]\label{bounds}
For $x,y>0$ and $k\in\mathbb Z_{\ge0}$,
\[
 D_k\le L(x,y)\le B_k .
\]
On this input domain the hypographs of $D_k$ and $B_k$ for nonnegative
output admit formulations with $k+3$ and $k+1$ three-dimensional rotated
second-order cones, respectively. The counts exclude affine constraints,
strict input conditions and any final cost constraints.
For $M\ge1$ put $c_k=\cosh(\log(M)/2^{k+1})$. Then
\begin{equation}\label{relgap}
 \max_{1/M\le x/y\le M}\frac{B_k}{D_k}
 =\frac{c_k+2}{3c_k^{1/3}}
 \le1+\frac{(c_k-1)^2}{9}.
\end{equation}
In particular the maximum of $B_k/D_k-1$ on this range is $O_M(16^{-k})$.
\end{prop}

\begin{proof}
Set $z=|\log(x/y)|/2^{k+1}$. Since $A_k/G_k=\cosh z$ and
$L/G_k=\sinh(z)/z$, it suffices to show
\[
 (\cosh z)^{1/3}\le\frac{\sinh z}{z}\le\frac{\cosh z+2}{3}
\]
with continuous value one at zero. For the upper bound compare
coefficients of $z^{2m}$ using $2m+1\ge3$ for $m\ge1$.
For the lower bound let $H=3\log(\sinh z/z)-\log\cosh z$. For $z>0$,
\[
 \begin{aligned}
 z\sinh z\cosh z\,H'(z)&=P(z)=z(3+2\sinh^2 z)-3\sinh z\cosh z,\\
 P'(z)&=4\sinh z\,(z\cosh z-\sinh z)\ge0 .
 \end{aligned}
\]
Since $P(0)=H(0)=0$, integration gives the claim.

The ratio $(c+2)/(3c^{1/3})$ increases for $c\ge1$, so the extreme
input ratios give the maximum. With $v=c^{1/3}\ge1$,
\[
 \frac{c+2}{3c^{1/3}}-1
 =\frac{(v-1)^2(v+2)}{3v}
 \le (v-1)^2\le\frac{(c-1)^2}{9}.
\]

\stage{Cone counts}
Let $\mathcal T_k(x,y)$ consist of the nonnegative arrays
$\xi=(\widetilde X_i,\widetilde Y_i,\widetilde G_i)_{i=0}^k$
starting at $(\widetilde X_0,\widetilde Y_0)=(x,y)$ with
\[
 \begin{aligned}
 \widetilde G_i^2&\le\widetilde X_i\widetilde Y_i &&(0\le i\le k),\\
 (\widetilde X_{i+1},\widetilde Y_{i+1})
 &=\tfrac12(\widetilde X_i+\widetilde G_i,\widetilde Y_i+\widetilde G_i)
 &&(0\le i<k).
 \end{aligned}
\]
Put $\widetilde A_k=(\widetilde X_k+\widetilde Y_k)/2$.
The exact trajectory in \eqref{iteration} belongs to $\mathcal T_k(x,y)$
and dominates every member coordinatewise by induction. Thus for $w\ge0$
\[
 \begin{aligned}
 w\le B_k &\iff \exists\,\xi\in\mathcal T_k(x,y):\quad
       3w\le\widetilde A_k+2\widetilde G_k,\\
 w\le D_k &\iff \exists\,\xi\in\mathcal T_k(x,y),\ p\ge0:\quad
       p^2\le\widetilde A_kw,\quad w^2\le\widetilde G_kp .
 \end{aligned}
\]
Indeed, the last two inequalities imply
$w^4\le\widetilde G_k^2\widetilde A_kw$. For $w>0$ division by $w$
gives $w^3\le A_kG_k^2$. Conversely, use the exact trajectory and
$p=\sqrt{A_kw}$, which works also for $w=0$. The $k+1$ root inequalities
cost one rotated cone each, and $D_k$ uses two additional cones.
\end{proof}

For $C\ge0$, $\beta>0$ and $1/M\le x/y\le M$,
\[
 \frac C{B_k^\beta}\le\frac C{L^\beta}\le\frac C{D_k^\beta}
 \le\left(\frac{c_k+2}{3c_k^{1/3}}\right)^\beta\frac C{B_k^\beta}.
\]
These inequalities pass to infima over a common feasible region.
For fixed $C$ and $\beta=1$ the cost constraint $tw\ge C$ with
$t,w\ge0$ uses a single rotated cone.

\Needspace{14\baselineskip}
\stage{Sizing}
By monotonicity it suffices to use $x=100-4y$, $1\le y\le99/4$.
For $h=10^{-12}$ write $\lfloor\cdot\rfloor_h$ for downward rounding
to this grid. A rounded root is certified by
\[
 q=\lfloor a^{1/m}\rfloor_h\quad\Longleftrightarrow\quad
 q^m\le a<(q+h)^m,\qquad q\in h\mathbb Z_{\ge0}.
\]
At $y=8.502759684$ round the five intermediate square roots down,
then round $(A_5X_5Y_5)^{1/3}$ down to obtain
$\underline D_5=28.054410696972$.

For a bound valid on the entire segment take $y_0=8.502757636$ and
\[
 r_{-1}=\frac{100-4y_0}{y_0},\qquad
 r_i=\lfloor\sqrt{r_{i-1}}\rfloor_h,\qquad 0\le i\le5 .
\]
The six constants, fixed independently of the variable $y$, are
\[
 \begin{array}{@{}lll@{}}
 r_0=2.785837454517 & r_1=1.669082818351 & r_2=1.291929881360\\
 r_3=1.136630934542 & r_4=1.066128948365 & r_5=1.032535204419 .
 \end{array}
\]
Starting at $(\widehat X_0,\widehat Y_0)=(100-4y,y)$, use
\[
 \widehat G_i=\tfrac12(\widehat X_i/r_i+r_i\widehat Y_i)
 \ \ge\sqrt{\widehat X_i\widehat Y_i}
\]
in the linear updates and in $B_5$. By induction the resulting
coordinates dominate those in \eqref{iteration}, so $\widehat B_5(y)$
is an affine majorant of $L$. Rational arithmetic at the two endpoints gives
\[
 \begin{aligned}
 28.05441151551968 &<\widehat B_5(1)<28.05441151551969,\\
 28.05441151589133 &<\widehat B_5(99/4)<28.05441151589134.
 \end{aligned}
\]
The maximum of the affine majorant occurs at an endpoint, so
\[
 \frac{1000}{\max\{\widehat B_5(1),\widehat B_5(99/4)\}}
 \le S_*\le\frac{1000}{\underline D_5}.
\]
Outward rounding to six decimals gives the bounds for \eqref{design}.

\stage{Transport}
Both $B_k$ and $D_k$ are positive, symmetric and concave by the
monotone concave updates and the geometric mean. Substitution into
\eqref{twostep} gives convex symmetric objectives, both minimized at
$u=1/2$. At $k=2$,
\[
 0.25541278
 <\frac{1}{8B_2(3/8,5/8)}
 \le \tfrac12\log(5/3)
 \le\frac{1}{8D_2(3/8,5/8)}<0.25541291 .
\]
Round the roots up for $B_2$ and down for $D_2$ on the same grid.
For a nonnegative weighted sum of edge costs with $1/M\le x/y\le M$
on every edge, the pointwise bound \eqref{relgap} passes to the infima
on a common feasible region independently of the number of edges.

\paragraph{Use of generative AI.}
ChatGPT assisted with developing and checking the mathematical arguments, preparing numerical certificates, and drafting and revising the exposition.
\clearpage
\phantomsection

\end{document}